\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{18,51,75}
\definecolor{accent}{RGB}{0,99,99}
\usepackage[colorlinks=true,citecolor=accent,urlcolor=accent,linkcolor=ink,
pdftitle={A weighted Fourier estimate for separated subset sums},
pdfauthor={Idriss Olivier Bado}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E_*}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cF}{\mathcal F}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\calT}{\mathcal T}
\begin{document}
\thispagestyle{empty}
\noindent{\small\sffamily\color{accent}\bfseries ADDITIVE COMBINATORICS \hfill 2 JANUARY 2027}\par
\noindent\textcolor{ink}{\rule{\linewidth}{0.75pt}}\par
\vspace{12pt}
\noindent{\color{ink}\LARGE\bfseries A weighted Fourier estimate for\\[3pt]separated subset sums\par}
\vspace{9pt}
\noindent{\large Idriss Olivier Bado}\par
\vspace{12pt}
\noindent\textbf{Abstract.}
We study lower bounds for the largest element of a set of $n$ positive integers
with distinct subset sums. Assuming the limiting Fourier comparison and
localization estimates in S.\ Chakraborty's preprint (arXiv:2612.41269v1),
we obtain a lower bound of $(\sqrt{2/\pi}+2^{-8192})2^n/\sqrt{n}$ for all
sufficiently large $n$. The argument replaces an average over dyadic
scales by a weighted integral with weight $x^{-5/2}$. A single localized
contribution leads to a linear model. Two well-separated contributions
lead to a sine model with contraction factor $\sqrt{2}-1$ in the weighted
integral estimate. The argument also applies to separated ternary sums.
The threshold in $n$ remains unspecified.

\section{Statement and scope}
For $q=2,3$ let $\nu_q=(q^2-1)/3$. A real row $a_1,\ldots,a_n$ is
\emph{separated} if the values of $\sum_i d_i a_i$ at distinct words
$d\in\{0,\ldots,q-1\}^n$ differ by at least one. Set
\[
 c=\sqrt{2/\pi},\qquad \kappa=2^{-8192}.
\]
\begin{theorem}\label{thm}
Assume the limiting comparison and localization estimates of
Chakraborty \cite[Sections 4--6 and Appendix A.1--A.4]{Ch}, specified
in Section~\ref{sec:input} below. For each $q\in\{2,3\}$ and all sufficiently
large $n$, every separated row satisfies
\begin{equation}\label{eq:max}
  \max_i |a_i| \ \ge\ \frac{c+\kappa}{\sqrt{\nu_q}}\frac{q^n}{\sqrt n}.
\end{equation}
\end{theorem}

For positive integers with distinct subset sums, take $q=2$.
The finite bound of Costa and Della Fiore \cite{CD} is
\[
 H_n=\sum_{j=0}^{n-1}\binom{j}{\lfloor j/2\rfloor}
     =\bigl(c+O(n^{-1})\bigr)2^n/\sqrt n.
\]
Thus \eqref{eq:max} exceeds $H_n$ eventually. Chakraborty
\cite[Theorem A.1]{Ch} already obtained a fixed gain, with explicit value
$2^{-2^{3074}}$. The aim here is to increase the explicit value by changing
the last estimate in that proof. No claim about the optimal constant or
a specific starting dimension follows.

\medskip
\noindent\textbf{Structure of the proof.}
Section~2 lists the limiting estimates used below. Section~3 gives two
weighted integral inequalities. The truncation estimates of Section~4
reduce the proof to a linear model in Section~5 and a two-center
model in Section~6. Section~7 compares the resulting bound with $H_n$.

\medskip
{\noindent\small \textit{2020 Mathematics Subject Classification.} 11B13.\par
\noindent\textit{Keywords.} Distinct subset sums, Fourier analysis, additive combinatorics.\par}
\normalsize
\newpage
\section{Inputs from the limiting comparison}\label{sec:input}
Suppose \eqref{eq:max} fails along a sequence of dimensions tending to
infinity. Reversing the digits for a negative entry permits positive
entries throughout. Put
\[
 L_n^2=1/3+\nu_q\sum_i a_i^2,\qquad D_n=L_n/q^n.
\]
A uniform choice among $q^n$ separated values has variance at least
$(q^{2n}-1)/12$, by comparing pairwise distances with those of consecutive
integers. Adding independent uniform noise on $[-1/2,1/2]$ gives variance
$L_n^2/4$. Hence $D_n\ge1/\sqrt3$ and $\max_i a_i/L_n=O(n^{-1/2})$.
After centering and dividing by $L_n$, the density is $D_n$ on disjoint
interval interiors and zero elsewhere. The central limit theorem gives weak convergence to the law with
density $c\,p(x)$ with $p(x)=e^{-2x^2}$. Comparing masses on
$[-u,u]$ and then letting $u\downarrow0$ gives, along a subsequence,
\[
 D_n\longrightarrow D_\infty\in[c,c+\kappa],\qquad
 \beta=c/D_\infty,\quad K=2\pi c,\quad 0\le1-\beta\le\kappa/c .
\]
These are the hypotheses used in \cite[(A.3)--(A.11)]{Ch}. The prescribed
numerical value of the gap is used when choosing scales in (A.12).
Here is what we use before that choice.

\paragraph{Spectrum and lower comparison.}
Write $\E$ for integration against the positive remainder measure in
\cite[(A.8)]{Ch}, of mass at most one. A sample consists of a real
entire function $g$ (real on $\R$), its real zeros $b$ counted with
multiplicity, and $1/4\le a\le1/2$. Define
\begin{align*}
 G(x)&=\int_{\R}g(s)e^{-\ii xs}\dd s,&
 T_b[G](x)&=\int_0^x e^{\ii by}G(y)\dd y,\\
 \cQ_g(x)&=a|G(x)|^2+\sum_b|T_b[G](x)|^2,&
 V(x)&=\E |G(x)|^2 .
\end{align*}
The formulas from \cite[(A.8), (A.10)]{Ch} are
\begin{equation}\label{eq:low}
 V(x)=K(p(x)-\beta p(x)^2),\qquad
 \E\cQ_g(x)\ge\tfrac12 V(x)-\pi\kappa.
\end{equation}
Indeed $M_b(x)-M_b(0)=-\ii T_b[G](x)$ in the notation of that paper.
The loss in its comparison is at most $K(1-\beta)/2\le\pi\kappa$.

\paragraph{Vertical translates.}
For each $v>0$, put $J_v=e^{-v^2/2}\int_{\R}|g(s+\ii v)|^2\dd s$.
Equation (A.7) of \cite{Ch} gives $\E J_v\le1$ and, off the zeros,
\begin{equation}\label{eq:vertical}
 e^{-v^2/2}|g(s+\ii v)|^2
 =g(s)^2e^{(a-1/2)v^2}\prod_b\left(1+\frac{v^2}{(s-b)^2}\right).
\end{equation}

\paragraph{Localization.}
Use the nonnegative random variable $B$ of \cite[Appendix A.2]{Ch}
with $\E B^2\le1$. Lemma 5.1 and (A.14)--(A.16) there provide one or two
Voronoi cells $I_j$ partitioning the line up to endpoints, with centers
$z_j=u_j+\ii v_j$, $v_j>0$. Write
\[
 Y_j=\big((z_j-b)^{-1}\big)_b,\qquad
 D_0(s)=\sum_b(s-b)^{-2}.
\]
Then
\begin{align}
 a+\|Y_j\|^2&\le5/8,\label{eq:y}\\
 g(s)^2(1+D_0(s))&\le4B^2e^{-(|s-u_j|+v_j)^2/512^2}
       \qquad(s\in I_j\text{ a.e.}).\label{eq:decay}
\end{align}
For two centers let $\ell=u_2-u_1>0$, after relabeling. The Gram
identity in \cite[Section 5.2]{Ch} gives
\begin{equation}\label{eq:gram}
 |a+\langle Y_1,Y_2\rangle|
 \le 2(v_1+v_2)/\ell\le 4/100 .
\end{equation}
Only these statements from the limiting theory are required.

\section{Two weighted integrals}
The same weight controls the linear contribution at a single center
and the oscillations of a pair of opposite masses.

\begin{lemma}\label{lem:linear}
For $d\ne0$ and $r>0$,
\[
 \int_0^r x^{-5/2}\left|\int_0^x y e^{\ii dy}\dd y\right|^2\dd x
 \le d^{-2}\int_0^r x^{-1/2}\dd x .
\]
\end{lemma}
\begin{proof}
Subtract $x^2/d^2$ from the squared modulus. The difference is
$2(1-\cos z-z\sin z)/d^4$, with $z=|d|x$. For $T>0$,
\[
 \int_0^T\frac{1-\cos z-z\sin z}{z^{5/2}}\dd z
 =-\frac{1-\cos T}{T^{3/2}}
   -\frac12\int_0^T\frac{1-\cos z}{z^{5/2}}\dd z\le0 .
\]
The boundary term at the origin vanishes.
\end{proof}

\begin{lemma}\label{lem:sine}
For $T>0$,
\[
 \int_0^T(1-\cos z)^2 z^{-5/2}\dd z
 \le(\sqrt2-1)\int_0^T\sin^2 z\,z^{-5/2}\dd z .
\]
\end{lemma}
\begin{proof}
Write $F(T)=\int_0^T (1-\cos z)z^{-5/2}\dd z$. The integral on the
left is $2F(T)-\sqrt2 F(2T)$, and the sine integral on the right is
$\sqrt2 F(2T)$ before multiplication by $\sqrt2-1$. Use $F(T)\le F(2T)$.
\end{proof}

\section{Cutoffs and approximation errors}\label{sec:errors}
We choose the following parameters. The three heights $w_k$ serve different purposes in the vertical estimates.
\begin{align}
 t&=2^{-128},& r&=t^{23},& h&=t^{32},& \lambda&=t^5,\label{par1}\\
 R&=2^{20},& D&=t^{-12},& \sigma&=t^7,& D'&=t^2/r,\label{par2}\\
 w_0&=t^{-1/2},& w_1&=t^{-4},& w_2&=t^{-3}.\label{par3}
\end{align}
In particular $\kappa=h^2$. For a nonnegative function $P$ write
\[
 [P]=\frac1{2\sqrt r}\int_{\lambda r}^{r}P(x)x^{-5/2}\dd x,
 \qquad [P]_0=\frac1{2\sqrt r}\int_{0}^{r}P(x)x^{-5/2}\dd x.
\]
Thus $[x^2]_0=1$, $[x^2]=1-t^{5/2}$ and $[1]\le t^{-8}r^{-2}$.
We shall prove the samplewise estimate
\begin{equation}\label{eq:target}
 [\cQ_g]\le(1/2-t)[|G|^2]+t^2 W^2+2^{106}t^2 U^2 ,
\end{equation}
with the following measurable majorants:
\begin{align*}
 U&= B+\sum_{k=0}^2\sqrt{J_{w_k}}
   +h^{-1}|G(0)|+h^{-1}\left(h^{-1}\int_0^h|G(y)|^2\dd y\right)^{1/2},
 & W&=2^{55}U .
\end{align*}
For $0\le y\le h$, \eqref{eq:low} gives $V(y)\le 24h^2$.
Cauchy--Schwarz therefore gives
\begin{equation}\label{eq:UW}
  \E U^2\le6(4+48)<2^9,\qquad \E W^2<2^{119}.
\end{equation}
All choices of centers below are made separately for each sample. Neither
side of \eqref{eq:target} involves these choices.

\paragraph{Truncation.}
Let $E_j=\{s\in I_j:|s-u_j|+v_j\le R\}$. Direct integration of
\eqref{eq:decay} gives
\begin{align}
 \int_{I_j}(1+|s-u_j|)^2 |g(s)|(1+\sqrt{D_0(s)})\dd s
 &\le 2^{40}B,\label{eq:moment}\\
 \int_{I_j\setminus E_j}(1+|s-u_j|)^2 |g(s)|(1+\sqrt{D_0(s)})\dd s
 &\le h^2 B .\label{eq:tail}
\end{align}
Indeed both are bounded by $8B\int_A^\infty(1+y)^2 e^{-y^2/2^{19}}\dd y$
with $A=0,R$ respectively. For the tail extract $e^{-R^2/2^{20}}$
before integrating the remaining Gaussian.

Call a cell active if $m_j=\int_{E_j}|g(s)|\dd s>hU$.
For active cells write
\[
 F_j(y)=\int_{E_j}e^{-\ii (s-u_j)y}g(s)\dd s,\quad
 c_j=F_j(0),\quad P(y)=\sum_{j\ {\rm active}}e^{-\ii u_jy}F_j(y).
\]
We have $\|F'_j\|_\infty,\|F''_j\|_\infty\le 2^{40}U$ and
$|G-P|\le 4hU$. In particular $|\sum c_j|\le5hU$.
For two active cells, letting $P_c(y)=\sum c_j e^{-\ii u_j y}$, one has
\begin{equation}\label{eq:mass}
 \min(\ell,h^{-1})(|c_1|+|c_2|)\le W .
\end{equation}
Indeed, since $c_j$ are real,
\[
 \frac1h\int_0^h |P_c|^2\dd y
 =c_1^2+c_2^2+2c_1c_2\frac{\sin(h\ell)}{h\ell}
 \ge \tfrac18\min(1,h^2\ell^2)(c_1^2+c_2^2).
\]
Here $1-|\sin z/z|\ge\min(1,z^2)/8$, by the sine series for
$0\le z\le2$ and $|\sin z|\le1$ otherwise. The root mean square of
$P_c$ is at most $(5+2^{41})hU$, proving \eqref{eq:mass}.
Consequently, for all $y\ge0$,
\begin{equation}\label{eq:size}
 |G(y)|\le 4(h+y)W .
\end{equation}
For $\ell\le h^{-1}$ use $|e^{-\ii\ell y}-1|\le\ell y$ and the
bound on $c_1+c_2$. For $\ell>h^{-1}$ use $|c_1|+|c_2|\le hW$.
The same estimate with zero or one active cell follows directly.

\paragraph{Restricting the zeros.}
Choose a cutoff $D_*\in\{D,D'\}$ and let
$\cF=\{b:|z_j-b|>D_*\text{ for every original cell }j\}$.
There are at most $2D_*^2$ omitted zeros by \eqref{eq:y}. For
$\lambda r\le x\le r$ equation \eqref{eq:size} implies
\begin{equation}\label{eq:omitted}
 \sum_{b\notin\cF}|T_b[G](x)|^2\le128t^4 x^2W^2
\end{equation}
since $h\le x$ and $D_*r\le t^2$.
For active cells set $X_j=((u_j-b)^{-1})_{b\in\cF}$ and
$A_j=a+\|X_j\|^2$. As $v_j\le R$, the reciprocal identity implies
\begin{equation}\label{eq:real}
 \|X_j-(Y_j)_{\cF}\|\le 2R/D_*,\qquad \|X_j\|\le1 .
\end{equation}
Write $\calT$ for $(T_b)_{b\in\cF}$. We have
\begin{equation}\label{eq:truncate}
 \|\calT[G-P](x)\|\le 16 hU .
\end{equation}
Indeed the norm of the vector of integrals
$\int_0^x e^{\ii(b-s)y}\dd y$ is at most $2\sqrt{D_0(s)}$.
Use \eqref{eq:tail} on the tails. On any discarded core, $|s-z_j|\le R$,
so the restricted reciprocal vector has norm at most
$(1-R/D_*)^{-1}\|Y_j\|\le 2$. This proves \eqref{eq:truncate}.
For any active center $u_j$, integration by parts also gives
\begin{equation}\label{eq:parts}
 \norm{\calT[e^{-\ii u_j\,\cdot}E](x)}
 \le\|X_j\|\left(2|E(0)|+2x\sup_{0\le y\le x}|E'(y)|\right).
\end{equation}
The same bound holds on any further restriction of $\cF$.

\paragraph{A vertical estimate.}
For any active cell and $w\in\{w_0,w_1,w_2\}$, \eqref{eq:vertical} gives
\begin{equation}\label{eq:transfer}
 J_w\ge e^{(A_j-1/2-\sigma)w^2}
 \int_{E_j}g(s)^2
 \prod_{b\notin\cF}\left(1+\frac{w^2}{(s-b)^2}\right)\dd s .
\end{equation}
In fact $\log(1+z)\ge z/(1+z)$ for $z\ge0$, and
$|u_j-b|\ge D_*/2$ on $\cF$. Thus for $s\in E_j$,
\[
 \sum_{b\in\cF}\frac1{(s-b)^2+w^2}
 \ge\left(1-\frac{4(R+w)}{D_*}\right)\|X_j\|^2
 \ge\|X_j\|^2-\sigma .
\]
Here $4(R+w_1)/D<\sigma$. A zero within $R$ of $u_j$ lies outside
$\cF$ and supplies a factor at least $w^2/(4R^2)$ on $E_j$.

\paragraph{Passing back from a model.}
We record the common error estimate to be used below. Suppose that a
scalar $G_0(x)$ and a vector $Z(x)$ indexed by $\cF$ satisfy
\begin{align}
 |G_0|,\ \|Z\|&\le 8xW &&(0\le x\le r),\label{eq:modelsize}\\
 |G-G_0|+\|\calT[G]-Z\|&\le t^{5/2}xW &&(\lambda r\le x\le r).\label{eq:modelerr}
\end{align}
If $a[|G_0|^2]_0+[\|Z\|^2]_0\le (1/2-t)[|G_0|^2]_0+E_0$,
then
\begin{equation}\label{eq:pass}
 [\cQ_g]\le (1/2-t)[|G|^2]+t^2W^2+E_0 .
\end{equation}
Indeed each squared norm changes by at most $17t^{5/2}x^2W^2$ on the
truncated interval. The portion of $[|G_0|^2]_0$ below $\lambda r$
is at most $64\sqrt\lambda W^2$. Including \eqref{eq:omitted}, the
total cost is bounded by $(115t^{5/2}+128t^4)W^2<t^2W^2$.
In particular, if no cell is active, take $G_0=Z=0$ and use
\eqref{eq:truncate} together with $h/x\le t^4$.

\section{The linear model}
Use $D_*=D$ for one active cell and $D_*=D'$ for two active cells
with $\ell\le t^3/r$. Label a single active cell by $1$.
Let $H(y)=e^{\ii u_1 y}P(y)$ and $J=H'(0)$, and set
\[
 G_0(x)=e^{-\ii u_1 x}Jx,\qquad Z(x)=\calT[G_0](x).
\]
Then $|H(0)|\le5hU$, $|J|\le2W$, and
\[
 \sup_{0\le y\le r}|H'(y)-J|\le 8t^3 W .
\]
For one cell this follows from the second derivative bound. For two
cells differentiate $F_1(y)+e^{-\ii\ell y}F_2(y)$ twice. The bound follows
from $r\ell\le t^3$, $\ell |c_2|\le W$ and
$|F_2(y)|\le |c_2|+2^{40}rU$.
Applying \eqref{eq:parts} to $H(y)-Jy$ and using \eqref{eq:truncate}
proves \eqref{eq:modelerr}. Applying it to $Jy$ gives
\eqref{eq:modelsize}. Lemma~\ref{lem:linear}, summed over $\cF$, yields
\begin{equation}\label{eq:linear}
 a[|G_0|^2]_0+[\|Z\|^2]_0\le A_1|J|^2,\qquad [|G_0|^2]_0=|J|^2 .
\end{equation}

\paragraph{Two nearby centers.}
Here $\|X_1-X_2\|\le 2\ell/D'\le2t$ by the reciprocal identity.
On the full zero set, \eqref{eq:y} and \eqref{eq:gram} imply
$\|Y_1+Y_2\|^2\le5/4-4a+8/100$. Restricting to $\cF$ and applying
\eqref{eq:real} gives
\[
 4\|X_1\|^2\le \|Y_1+Y_2\|^2+32t,\qquad A_1<3/8 .
\]
Thus \eqref{eq:pass} applies with $E_0=0$.

\paragraph{One active cell.}
Let $b_0=(A_1-1/2+t)_+$. If there is no zero within $R$ of $u_1$,
then $g$ has constant sign on the core, whence
$|J|\le R|c_1|\le5RhU$. Otherwise \eqref{eq:transfer} at $w=w_0$
and Cauchy--Schwarz give
\[
 |J|^2\le 2R^3\int_{E_1}g(s)^2\dd s
 \le 8R^5t \exp\bigl(-(A_1-1/2-\sigma)/t\bigr)J_{w_0}.
\]
When $b_0>0$, the product of $b_0$ with this exponential is at most
$et$, by $z e^{-z}\le 1/e$ and $\sigma<t$. In both cases
\[
 b_0|J|^2\le 2^{106}t^2 U^2 ,
\]
using $R^5=2^{100}$ and $b_0\le2$. This proves \eqref{eq:target}
via \eqref{eq:linear} and \eqref{eq:pass}.

\section{Two separated centers}
Suppose both cells are active and $\ell> t^3/r=t^{-20}$.
Take $D_*=D$. The Gram identity and two vertical heights constrain
both the location of the zeros and the shape of the two contributions.

\subsection{Rigidity of the reciprocal vectors}
First,
\begin{equation}\label{eq:rigid}
 |a+\langle X_1,X_2\rangle|\le\sigma,\qquad A_j\le1/2+2\sigma.
\end{equation}
To see the first assertion, consider the indices $|z_1-b|\le D$.
There are at most $D^2$ of them, and each has $|z_2-b|\ge\ell/2$.
By Cauchy--Schwarz their contribution to the full inner product has
modulus at most $2D/\ell$. The same holds at the other center.
By \eqref{eq:gram} and \eqref{eq:real} the total bound is
$4R/\ell+4D/\ell+4R/D<\sigma$.
For the second assertion, if $A_j>1/2+2\sigma$, then
\eqref{eq:transfer} with $w=w_1$ gives
\[
 U^2\ge J_{w_1}\ge e^{\sigma w_1^2}\frac{m_j^2}{2R}
 >e^{t^{-1}}\frac{h^2 U^2}{2R}>U^2 .
\]
Here activity implies $U>0$, and $t^{-1}=2^{128}>\log(2R/h^2)$.

Expanding the square in \eqref{eq:rigid} yields
\[
 0\le\|X_1+X_2\|^2\le A_1+A_2-4a+2\sigma
 \le 1-4a+6\sigma .
\]
Since $a\ge1/4$, we conclude that
\begin{equation}\label{eq:antipodal}
 a\le 1/4+2\sigma,\quad
 \|X_1+X_2\|\le 3t^{7/2},\quad
 A_j\ge1/2-4\sigma,\quad
 \|X_j\|^2\le1/4+2\sigma .
\end{equation}

\subsection{Replacing each cell by its signed mass}
We claim that
\begin{equation}\label{eq:slope}
 \|F'_j\|_\infty\le R m_j\le t^3 W.
\end{equation}
If $g$ has no zero within $R$ of $u_j$, then $m_j=|c_j|$.
By \eqref{eq:mass} this is at most $W\max(h,1/\ell)\le t^{20}W$.
Otherwise retain one nearby zero in \eqref{eq:transfer} and use
\eqref{eq:antipodal} at the smaller height $w_2$. This gives
\[
 U^2\ge J_{w_2}\ge e^{-5\sigma w_2^2}
 \frac{w_2^2}{4R^2}\frac{m_j^2}{2R} .
\]
Since $5\sigma w_2^2=5t<1$, we obtain
$R m_j\le\sqrt{8eR^5}\,t^3U\le t^3W$. This proves \eqref{eq:slope}.

Set $m=(u_1+u_2)/2$, $z=\ell x/2$. If $\ell\le h^{-1}$ let
$C=c_1$, otherwise let $C=0$. Then $|C|\ell\le W$ and
$|c_1-C|+|c_2+C|\le 5hW$. Consider
\begin{equation}\label{eq:sinemodel}
 G_0(x)=C(e^{-\ii u_1x}-e^{-\ii u_2x})=2\ii C e^{-\ii mx}\sin z,
 \qquad Z(x)=\frac{2C}{\ii}(1-\cos z)X_1 .
\end{equation}
Equations \eqref{eq:truncate}, \eqref{eq:parts} and \eqref{eq:slope}
applied to the two cells give
\begin{equation}\label{eq:approx}
 |G-G_0|+\|\calT[G]-\calT[G_0]\|\le 64(h+t^3x)W.
\end{equation}

\subsection{The midpoint phase}
The vector $\calT[G_0]$ still has a phase depending on the zero $b$.
We show that
\begin{equation}\label{eq:phase}
 \|\calT[G_0](x)-Z(x)\|\le 6xW\|X_1+X_2\|.
\end{equation}
Write $X_{jb}=(u_j-b)^{-1}$. The exact expression is
\[
 T_b[G_0](x)=\frac C{\ii}
 \left\{X_{1b}(1-e^{\ii(b-u_1)x})-X_{2b}(1-e^{\ii(b-u_2)x})\right\}.
\]
For $|b-m|\le\ell$, replace $X_{2b}$ by $-X_{1b}$. The error is
at most $(3/2)xW|X_{1b}+X_{2b}|$. The resulting expression is
$2CX_{1b}(1-e^{\ii(b-m)x}\cos z)/\ii$.
Removing the residual phase costs at most $2|C|x|b-m||X_{1b}|$.
The identity
\[
 2|b-m||X_{1b}|=|u_2-b||X_{1b}+X_{2b}|
\]
bounds this by another $(3/2)xW|X_{1b}+X_{2b}|$.
For $|b-m|>\ell$ the same identity gives
$|X_{1b}|\le(3/4)|X_{1b}+X_{2b}|$.
Apply \eqref{eq:parts} at $u_1$ to $C(1-e^{-\ii\ell y})$
on this set. Its derivative has modulus at most $W$.
Also $|Z_b(x)|\le xW|X_{1b}|$ since $1-\cos z\le |z|$.
Combining the two restrictions gives \eqref{eq:phase}.

Thus \eqref{eq:modelsize} follows from \eqref{eq:sinemodel}, and
\eqref{eq:modelerr} follows from \eqref{eq:antipodal},
\eqref{eq:approx}, \eqref{eq:phase} and $h/x\le t^4$ on the
truncated interval. Lemma~\ref{lem:sine} with $T=\ell r/2$ now gives
\[
 a[|G_0|^2]_0+[\|Z\|^2]_0
 \le \bigl(a+(\sqrt2-1)\|X_1\|^2\bigr)[|G_0|^2]_0
 \le \sqrt2(1/4+2\sigma)[|G_0|^2]_0 .
\]
The last coefficient is less than $3/8$. Equation \eqref{eq:pass}
proves \eqref{eq:target} in the remaining case.

\subsection{Why this weight works}
The exponent $5/2$ is a convenient interior choice. Both integral
estimates admit a common range. For $1<\alpha<2$, set
\[
 F_\alpha(T)=\int_0^T (1-\cos z)\,z^{-1-\alpha}\dd z.
\]
In the linear model the signed error is controlled by
\[
 \int_0^T (1-\cos z-z\sin z)\,z^{-1-\alpha}\dd z
 =-(1-\cos T)T^{-\alpha}+(1-\alpha)F_\alpha(T)\le0 .
\]
For the two-center model the ratio of the two weighted integrals is
\[
 \frac{\int_0^T(1-\cos z)^2 z^{-1-\alpha}\dd z}
      {\int_0^T\sin^2 z\,z^{-1-\alpha}\dd z}
 =2^{2-\alpha}\frac{F_\alpha(T)}{F_\alpha(2T)}-1
 \le 2^{2-\alpha}-1 .
\]
The last bound is below one and is sharp as $T\to\infty$,
since $F_\alpha$ then tends to a finite positive limit. The choice
$\alpha=3/2$ gives a fixed margin in the sine estimate and makes the
discarded integral of the squared linear model proportional to
$\sqrt{\lambda}$. These two properties allow the same frequency interval
to be used for every sample.

\newpage
\section{Conclusion}
For $0\le x\le r$ we have $p(x)\ge1/2$, $1-p(x)\ge x^2$ and $K>4$.
Consequently $V(x)\ge x^2$ by \eqref{eq:low}. Integrate
\eqref{eq:target} against the remainder measure, using Tonelli's theorem
on the nonnegative terms. Comparison with \eqref{eq:low} and
\eqref{eq:UW} yields
\begin{align*}
 t(1-t^{5/2})&\le t[V]\le \pi\kappa[1]+t^2\E W^2+2^{106}t^2\E U^2\\
 &\le \pi t^{10}+2^{119}t^2+2^{115}t^2<t/2 .
\end{align*}
Here $\kappa t^{-8}r^{-2}=t^{64-8-46}=t^{10}$.
The contradiction proves Theorem~\ref{thm} under the stated inputs.
\hfill$\square$

\paragraph{When the two lower bounds cross.}
For clarity, the comparison of the expressions has an explicit
sufficient threshold. Write $B_n=\binom{n}{\lfloor n/2\rfloor}$.
By the Wallis inequality for even $n$, and $B_{2k-1}=B_{2k}/2$ for
odd $n$, we have $B_n\le c\,2^n/\sqrt n$ for $n\ge1$. The recurrence
$H_{n+1}=H_n+B_n$ gives
\[
 H_n\le c(1+2/n)2^n/\sqrt n \qquad(n\ge8).
\]
Indeed $H_8=78$, and the induction step reduces to
$(1+1/n)^{3/2}\le1+2/(n+1)$, which follows by squaring for $n\ge8$.
Thus the expression in \eqref{eq:max} for $q=2$ exceeds $H_n$
for $n\ge2^{8193}$, since $2c/n<\kappa$ there. Applying the theorem
also requires $n$ above its unspecified compactness threshold.

\paragraph{Relation to the deficits.}
In the binary case, let $N=\max_i a_i$ with positive entries and
$d_i=N-a_i$. For a sequence of separated rows with
$N=O(2^n/\sqrt n)$ the argument actually gives
$\liminf_n L_n/2^n>c+\kappa$. Indeed, a subsequence with limit at most
$c+\kappa$ would satisfy all the assumptions of Section~\ref{sec:input},
including $\max_i a_i/L_n=O(n^{-1/2})$. The strict margin in
the limit absorbs the $1/3$ in $L_n^2$. Hence for all sufficiently large
$n$ in this sequence,
\[
 N\sum_i d_i
 \ \le\ \sum_i d_i(2N-d_i)
 = nN^2-\sum_i a_i^2
 < nN^2-(c+\kappa)^2\,4^n .
\]
This concerns all coordinates and follows from the variance estimate.
It leaves open the question of recovering the gain by vertex
isoperimetry and arithmetic packing alone.

\paragraph{Scope and methodology.}
The proposed improvement is the weighted estimate \eqref{eq:target}.
The compactness, marking and localization arguments leading to
\eqref{eq:low}--\eqref{eq:gram} are taken from version~1 of \cite{Ch}.
The theorem assumes these estimates.

The author proposed the problem of improving the bandwidth bound and
checked and understood the full contribution. ChatGPT (OpenAI, GPT-6)
carried out the literature search, developed the weighted Fourier
argument, proposed the explicit constant, checked the estimates and
generated the manuscript. Python was used for numerical checks.
No formal proof verification is claimed.

\end{document}